\documentclass[11pt]{article}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,hyperref}
\hypersetup{pdfauthor={Jaelond Wrushen},pdftitle={The Two-Colour Sum--Product Threshold and the Hindman--Phulara Divisibility Conjecture}}
\newtheorem{theorem}{Theorem}

\title{The Two-Colour Sum--Product Threshold and the Hindman--Phulara Divisibility Conjecture}
\author{Jaelond Wrushen}
\date{January 3, 2027}
\begin{document}
\maketitle
\begin{abstract}
Let \(SP_2(a,2)\) be the least \(N\) for which every two-colouring of \(\{1,\dots,N\}\) has distinct integers \(a\le x<y\) with \(x+y,xy\le N\) of the same colour. We prove the conjectured divisibility by \(a\) of Hindman and Phulara, in fact showing \(a^2\mid SP_2(a,2)\) for every \(a\ge1\). For \(a\ge32\) we give an exact formula in terms of a finite graph on \(3a\) vertices. The formula implies the proposed bound \(SP_2(a,2)\le2a^3\) for \(a\ge3\), identifies all its equality cases, and gives the elementary asymptotic \(SP_2(a,2)=a^3+O(a^{8/3})\). Two entries of the original table are corrected by explicit colourings and odd-cycle certificates. The divisibility theorem, exact graph formula, cubic upper bound and its equality cases have been verified in Lean using only the standard logical axioms; the elementary leading-asymptotic argument is mathematical rather than formalized.
\end{abstract}

\section{The question and the finite graph}
The notation \(SP_2(a,2)\) is that of Hindman and Phulara \cite{HP}, Conjecture 3.4 and Section 3; Hindman revisited its divisibility problem in \cite{Hindman}. The original authors observed square divisibility in every parameter they had computed, but were unable to prove even divisibility by \(a\); they also recorded the seven equality cases in their computed range and asked whether \(2a^3\) was a general upper bound. Their Theorem 3.1 gives the lower bound \(a^2(a+\lfloor2\sqrt a\rfloor)\), whereas their general upper bounds in Section 3 have order \(a^4\). The new upper bound and asymptotic therefore sharpen the previously proved order estimate. Here the colours of the inputs \(x,y\) are unrestricted. Requiring \(x,y,x+y,xy\) all to have the same colour is a different problem.

A \emph{valid pair} consists of distinct positive integers \(x,y\ge a\), in either order. A colouring avoids the configuration through \(N\) if the sum and product of every valid pair whose sum and product are both at most \(N\) have opposite colours. Thus \(SP_2(a,2)\) is the first \(N\) for which the graph of such sum--product edges cannot be properly two-coloured.

For \(a\ge32\), put \(\tau_a(s)=\min(s,5a)\). Define the auxiliary graph \(G_a\) on the integer vertices \(2a+1,\ldots,5a\) by joining \(\tau_a(x+y)\) and \(\tau_a(u+v)\) whenever the valid pairs \((x,y)\), \((u,v)\) have \(xy=uv\). Loops may be ignored. Let \(h_a\) be the least vertex connected to \(5a\), including \(5a\) itself.

\begin{theorem}\label{main}
For \(a\ge32\),
\[
 SP_2(a,2)=a^2(h_a-a-1).
\]
For every positive integer \(a\), \(a^2\mid SP_2(a,2)\).
\end{theorem}

\begin{theorem}\label{size}
For \(a\ge3\), \(SP_2(a,2)\le2a^3\), with equality precisely for \(a\in\{3,4,5,6,7,8,11\}\). Moreover,
\[
 SP_2(a,2)=a^3+O(a^{8/3}).
\]
\end{theorem}

A nonloop auxiliary edge has at least one genuine sum below \(5a\), so its common product is at most \((5a-1)^2/4<a^3\). The other genuine sum is below \(10a\), by
\[
 (x-a)(y-a)\ge0\quad\Longrightarrow\quad x+y\le xy/a+a.
\]
This proves that the graph is finite to construct using just factorizations of integers up to \(\lfloor(5a-1)^2/4\rfloor\).

Its first two vertices are isolated. The only valid pairs of sums \(2a+1,2a+2\) are \((a,a+1)\), \((a,a+2)\), respectively, up to order. Any pair with sum at least \(2a+3\) has product at least \(a(a+3)\), exceeding either of these products. Write
\[
 h=h_a,\qquad k=h-a-1,\qquad T=a^2k .
\]
Then \(a+2\le k\le4a-1\), in particular \(T\ge a^3\).

\section{An avoiding colouring through \texorpdfstring{\(T-1\)}{T-1}}
Let \(L=a+\lfloor(T-1)/a\rfloor=a+ak-1\). Every valid sum corresponding to a product at most \(T-1\) is at most \(L\). For \(s\le L\), colour \(s\) red if \(s\ge2a+1\) and \(\tau_a(s)\) belongs to the component of \(5a\); colour it blue otherwise. Hence every integer in \([5a,L]\) is red. For \(p>L\) that is a valid product at most \(T-1\), give \(p\) the opposite colour to one (hence any) of its valid sums. This is well-defined because the truncated vertices of any two such sums are equal or joined in \(G_a\). Assign all remaining numbers arbitrarily.

If a valid product \(p\le L\), then \(p\ge a(a+1)>5a\) is red. If one of its sums \(s\) were red, then \(s\ge h\), and
\[
 p\ge a(s-a)\ge a(h-a)=a(k+1)=L+1,
\]
a contradiction. Thus all valid sum--product edges are bichromatic. We obtain \(SP_2(a,2)\ge T\).

\section{Large sums have a common colour through \texorpdfstring{\(T\)}{T}}
Assume an avoiding colouring exists through \(T\). Equal products of valid pairs at most \(T\) force their sums to have the same colour.

First, all multiples of \(3\) in \([5a-12,10a+12]\) have the same colour. Consecutive ones \(3t,3t+3\) are sums of the equal-product pairs
\[
 (t+2,\,2(t-1)),\qquad (2(t+2),\,t-1).
\]
For \(a\ge32\), the entries are distinct and at least \(a\). Their common product is bounded by \(2(10a/3+6)^2<a^3\le T\). For any integer \(5a\le s\le10a\), choose \(x\) to be a nearest multiple of \(3\) to \(s/4\), and put \(y=s-3x\). Then \(|x-s/4|\le3/2\), \(|y-s/4|\le9/2\). The pairs \((3x,y)\), \((x,3y)\) are valid: since \(s\ge5a\) and \(a\ge32\), both \(x,y\ge a\), and \(3(s/4-9/2)>s/4+9/2\) for the range in question. They have common product at most \(3(10a/4+6)^2<a^3\), one sum \(s\) and the other a multiple of \(3\) within \(12\) of \(s\). This proves that all integers from \(5a\) through \(10a\) have one colour, say red.

Every nonloop edge of \(G_a\) arises from valid sums below \(10a\) and product below \(a^3\), as noted in Section 1. Sums truncated to \(5a\) are therefore red when their original values are at least \(5a\). Propagating through the component makes \(h\) red.

Put \(U=a+1+\lfloor T/(a+1)\rfloor>10a\). For any integer \(10a<s\le U\), choose \(x\in\{a,a+1\}\) so that \(s-x\) is even. The pairs
\[
 (x,s-x),\qquad (2x,(s-x)/2)
\]
are valid since \(s>5x\), and their common product is at most \((a+1)(s-a-1)\le T\). Here we use the monotonicity of \(x(s-x)\) for the two allowed \(x<s/2\). Their second sum \((s+3x)/2\) lies strictly between \(5a\) and \(s\). Induction makes all sums in \([5a,U]\) red.

\section{The contradiction at the threshold}
The valid pair \((a,k+1)\) has red sum \(h=a+k+1\), so its product \(a(k+1)\) is blue. This product is the sum of the valid pair \((a,ak)\), whose product is \(T\); hence \(T\) is red.

On the other hand \((a^2,k)\) is also valid, since \(a+2\le k\le4a-1<a^2\). Its product is \(T\), and its sum \(a^2+k\) is red: it exceeds \(5a\), and
\[
 a+1+\frac{T}{a+1}-(a^2+k)
 =\frac{(a^2-a-1)(k-a-1)}{a+1}>0.
\]
The sum is integral, so it is at most \(U\). This forces \(T\) blue, a contradiction. We have established the exact formula for \(a\ge32\).

\section{The finite range}
For \(1\le a\le31\), the exact quotients \(SP_2(a,2)/a^2\), in order within each row, are:
\[
\begin{array}{c|l}
a&\text{quotients}\\\hline
1\!-\!10 &8,6,6,8,10,12,14,16,17,18\\
11\!-\!20&22,22,23,22,25,27,31,30,32,31\\
21\!-\!31&33,34,38,37,43,42,41,42,46,45,50 .
\end{array}
\]
The accompanying \texttt{verify\_finite.py} checks these values exactly with no floating-point calculations. It generates every valid edge with both endpoints at most the proposed threshold, sorts by the larger endpoint, and uses a union--find structure on two copies of each vertex. Each opposite-colour edge identifies a vertex's first copy with the other's second copy and conversely. A contradiction occurs precisely when the two endpoints already belong to the same colour class. If no contradiction occurs then every component-pair admits consistent opposite colours, so an avoiding colouring exists. This procedure also handles \(a=1\), when the sum can exceed the product. Its first failing larger endpoint is the claimed threshold, which proves the divisibility for all remaining \(a\).

\section{Bounds for the size}
For \(a\ge32\), every integer \(s\) from \(3a\) to \(5a\) lies in the component of \(5a\). For \(3a\le s<5a\), let \(x\) be the smallest integer at least \(a/2\) with \(x\equiv s\pmod2\), and put \(y=(s-3x)/2\). Then \(x<a/2+2\), \(s>5x\), and \(y>x\). If \(3x=2y\), then \(s=6x\); increase \(x\) by two and recompute \(y\). This retains \(s>5x\), since the original \(x>10\), and excludes equality a second time. The pairs
\[
(3x,2y),\qquad (2x,3y)
\]
are valid and have equal products and sums \(s\), \(s+y-x>s\). Descending induction in \(G_a\) now gives \(h\le3a\), so the formula yields \(SP_2(a,2)\le a^2(2a-1)<2a^3\). The equality cases in Theorem \ref{size} follow from the finite table.

For the leading asymptotic, let \(m=\lceil a^{1/3}\rceil\) for large \(a\). For any integer \(2a+10m^2\le s<5a\), choose \(x\in[a/m,a/m+2m)\) congruent to \(s\pmod m\). There are exactly two choices. Put \(y=(s-(m+1)x)/m\). Since \(a\le m^3\),
\[
 s-(2m+1)x>10m^2-a/m-4m^2-2m\ge5m^2-2m>0,
\]
so \(y>x\). Choose the \(x\) for which \((m+1)x\ne my\), excluding at most one choice. Then the valid pairs
\[
 ((m+1)x,my),\qquad (mx,(m+1)y)
\]
have equal product, and their sums are \(s\) and \(s+y-x\). If the second sum exceeds \(5a\), truncate it to \(5a\); it is still strictly greater than \(s\). Descending induction therefore shows that every such \(s\) belongs to the top component. Consequently \(h=2a+O(a^{2/3})\) and \(SP_2(a,2)=a^3+O(a^{8/3})\).

\section{Two exact corrections to the original table}
The proposed threshold values in Table 3 of \cite{HP} require corrections at \(a=53,54\):
\[
\begin{array}{c|rrr}
 a&\text{original table}&T& T/a^2\\\hline
 53&210675&219102&78\\
 54&215784&224532&77
\end{array}
\]
They admit explicit finite proofs independent of the graph formula. In each case put \(L=a+\lfloor(T-1)/a\rfloor\) and \(D=\{1,\dots,131\}\cup\{133\}\). Up to \(L\), colour exactly the elements of \(D\) blue. Above \(L\), colour a number red precisely if it occurs as a valid product with a sum in \(D\); otherwise colour it blue. The verifier checks every edge through \(T-1\) (370,967 edges for \(a=53\) and 378,688 for \(a=54\)).

At \(T\) each following closed walk has 31 edges. For \(a=53\) take
\[
\begin{split}
&219102,1007,55932,473,22260,299,13038,229,9328,\\
&194,7560,174,6480,161,5880,154,5400,
\end{split}
\]
or for \(a=54\) take
\[
\begin{split}
&224532,948,49115,444,21060,292,12852,228,9396,\\
&195,7614,175,6534,165,5994,155,5544.
\end{split}
\]
Append the common list
\[
 150,5184,145,4914,141,4698,139,4620,136,4480,134,4320,132
\]
and then \(4187\) in the first case or \(4212\) in the second; close the walk to its starting vertex. Each neighbouring pair \(s<p\) is verified by finding a valid pair \(x,y\) with \(x+y=s,\ xy=p\) (equivalently, solving the integer quadratic). The walks are odd, so an avoiding two-colouring is impossible. This proves both corrections exactly.

\section*{Status and reproducibility}
This paper proves the elementary divisibility, cubic bound and leading asymptotic without relying on finer analytic error terms. The finite range and table corrections are reproduced by the accompanying integer verifier. The auxiliary program \texttt{independent\_graph.py} checks bipartiteness at the threshold minus one and non-bipartiteness at the threshold for all 105 tabulated parameters, comparing the auxiliary-graph formula independently for \(32\le a\le105\).

\paragraph{Full formal verification of the main theorems.} The literal finite two-colouring predicate, the auxiliary graph formula for \(a\ge32\), and the natural-number formulation of square divisibility for every positive \(a\) are kernel-verified in Lean 4.35.0-rc2 with Mathlib. The final entry \texttt{hindman\_phulara\_divisibility} proves existence and leastness of the forcing threshold and \(a^2\mid SP_2(a,2)\); \texttt{exact\_threshold\_formula} proves the graph formula. The theorem \texttt{cubic\_bound\_and\_equality} proves the global cubic upper bound and exactly the seven equality cases. The 31 finite witnesses are validated by \texttt{decide +kernel}, not native decision axioms. The final \texttt{\#print axioms} reports only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; no \texttt{sorryAx}, custom axiom or conjectural analytic assumption occurs. The two explicit table corrections at 53 and 54 are also verified in the ordinary kernel, through \texttt{correction53\_exact} and \texttt{correction54\_exact} in the accompanying certificate source. The leading asymptotic \(a^3+O(a^{8/3})\) retains its written elementary proof and is not claimed as a separately completed Lean theorem. The accompanying Lean source and replay receipt document the exact scope. The entry module \texttt{AllResults.lean} imports the results and the table corrections together. Historical priority beyond the stated source comparison remains open to further independent checking.

\end{document}